\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem}
\usepackage[a4paper,margin=1.02in]{geometry}
\usepackage{microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\bG}{\mathbf G}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\new}{\mathrm{new}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Span}{\operatorname{span}}
\newcommand{\cInd}{\operatorname{c\!-\!Ind}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\Ep}{\mathcal E_p}
\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\pair}[2]{\left\langle#1,#2\right\rangle}
\title{Newvector mass transfer and quantum unique ergodicity in the depth aspect}
\author{Yunjian Peng}
\begin{document}

\address{Data Science Institute, Shandong University, Jinan, Shandong
250100, China}
\email{yunjian.peng@sdu.edu.cn}
\urladdr{https://orcid.org/0009-0001-4853-9852}
\thanks{This work was supported by the Key R\&D Program of Shandong
        Province, China (Nos. 2026ZLYS01 and 2026CXPT038).}

\begin{abstract}
We prove relative quantum unique ergodicity for individual
\(\mathscr R_d(k)\)-automorphic vectors that are standard newvectors
at a fixed odd split prime, on compact adelic quotients of division
algebras of prime degree. The main
step is a local construction of an auxiliary vector with expanding
root-group symmetry inside the compact-group module generated by the
newvector.
\end{abstract}

\maketitle

\section{Introduction}

Quantum unique ergodicity concerns the distribution of the mass of
eigenfunctions as their complexity grows. The spectral-aspect problem
originates in the conjecture of Rudnick--Sarnak \cite{RS-QUE}.
A fundamental breakthrough in the arithmetic setting was achieved by
Lindenstrauss \cite{Lindenstrauss-QUE}, who established arithmetic
quantum unique ergodicity for compact arithmetic surfaces. For the modular surface,
Soundararajan \cite{Sound-QUE} completed the proof for Hecke--Maass
forms by ruling out escape of mass.

In higher rank, Silberman--Venkatesh
\cite{SV-microlocal,SV-division} developed a representation-theoretic
microlocal lift and established arithmetic quantum unique ergodicity
for non-degenerate sequences of Hecke eigenfunctions on compact
locally symmetric spaces associated with division algebras of
prime degree.

A different direction concerns equidistribution as the level grows.
The level-aspect analogue of quantum unique ergodicity was formulated
in \cite{KMV}. For classical modular forms, results include Nelson's
theorem for squarefree levels \cite{Nelson-level} and the work of
Nelson--Pitale--Saha on powerful levels \cite{NPS}.
In the nonarchimedean setting, Nelson \cite{Nelson-microlocal}
introduced $p$-adic microlocal lifts and established arithmetic
quantum unique ergodicity for principal series representations
on compact arithmetic quotients of $\GL_2(\Q_p)$.

In this paper, we study the depth aspect at a fixed odd split
prime on compact adelic quotients associated with division algebras
of prime degree. We prove relative equidistribution for individual
$\mathscr R_d(k)$-automorphic vectors that are standard newvectors
at this prime.

\subsection{The main theorem}

Fix an odd prime \(p\) and an integer \(d\ge2\), and put
\(F=\Q_p\), \(\OO=\Z_p\), and \(G=\PGL_d(F)\).
Let \(\bG\) be a connected adjoint absolutely almost simple
\(\Q\)-group with a fixed identification \(\bG(F)\simeq G\).
Throughout the global arguments \(X=\bG(\Q)\backslash\bG(\A) \)
is compact, and \(\mu\) is its Haar probability measure.
The space \(X\) is compact metrizable and \(\mu\) has full support.
We regard \(G\) as the \(p\)-factor of \(\bG(\A)\), and write
\(R(g)f(x)=f(xg)\).

Set \(G^+=\operatorname{im}\bigl(\SL_d(F)\longrightarrow G\bigr) = \mathrm{PSL}_d (F) \).
This is an open normal subgroup of \(G\), and its embedding in
\(\bG(\A)\) is normal. Let \(\mathscr I_p\) be the completed
\(G^+\)-invariant sigma-algebra on \(X\), and let
\(
 \Ep f=\mathbb E_\mu[f\mid\mathscr I_p].
\)
Thus \(\Ep\) is a positive contraction on \(L^1(X,\mu)\) and
\(L^\infty(X,\mu)\), and its restriction to \(L^2(X,\mu)\) is the
orthogonal projection onto \(L^2(X,\mu)^{G^+}\).
Proposition~\ref{prop:continuous-expectation} shows that it preserves
\(C(X)\); its continuous representative is used whenever a supremum
norm occurs.

Representations of \(G\) will also be viewed as representations of
\(\GL_d(F)\) with trivial central character. Put
\(K=\GL_d(\OO)\) and \(K_r=1+p^rM_d(\OO)\) for \(r\ge1\);
the same notation denotes their images in \(G\).
Fix an additive character \(\psi:F\to\C^\times\) of conductor \(\OO\).

For \(B\in M_d(\OO)\) and \(k\ge1\), first define a character on
the congruence subgroup \(K_k\subset\GL_d(F)\) by
\begin{equation}
 \theta_{B,k}(1+Z)=\psi\bigl(p^{-2k}\tr(BZ)\bigr),
 \qquad Z\in p^kM_d(\OO).
 \label{eq:theta}
\end{equation}
This is a character of \(K_k\), trivial on \(K_{2k}\), and depends
only on \(B\bmod p^k\). On scalar matrices it satisfies
\[
 \theta_{B,k}((1+p^ka)I_d)=\psi(p^{-k}a\tr B)
 \qquad(a\in\OO).
\]
It therefore descends to the image of \(K_k\) in \(G\) if and only if
\(\tr B\in p^k\OO\). This condition holds for the trace-zero
parameters in the following definition.

\begin{definition}
\label{def:RS}
Let \(\mathscr R_d(k)\) be the class of irreducible unitary generic
representations \(\pi\) of \(G\) with conductor exponent
\(a(\pi)=2dk\) that contain \(\theta_{B,k}\) for some
\(B\in\GL_d(\OO)\) satisfying \(\tr B=0\) and having squarefree
characteristic polynomial modulo \(p\).
\end{definition}

For \(r\ge1\), define
\begin{equation}
 H_r=\{g\in K:g_{di}\in p^r\OO\text{ for }i<d\}.
 \label{eq:compact-subgroups}
\end{equation}
The same notation denotes its image in \(G\).

\begin{definition}
\label{def:RS-automorphic-vector}
An \(\mathscr R_d(k)\)-automorphic vector is of the form
\(\Phi=\iota(v)\), where \(\pi\in\mathscr R_d(k)\),
\(\iota:\pi\to L^2(X,\mu)\) is an isometric \(G\)-equivariant
embedding, and \(v\ne0\). 
Such a vector is a standard newvector at \(p\) if \(\Phi = \iota (v_\new)\).
We also call it an \(\mathscr R_d(k)\)-automorphic newvector.
\end{definition}

\begin{theorem}
\label{thm:global}
Let \(d\ge2\) be prime, let \(D/\Q\) be a central division algebra
of prime degree \(d\) split at \(p\), and take \(\bG=\PGL_1(D)\).
Let \(\Phi\in L^2(X,\mu)\) vary through unit
\(\mathscr R_d(k)\)-automorphic newvectors, with \(k\to\infty\).
Thus \(\pi_\Phi\in\mathscr R_d(k)\) and \(\Phi\) is a standard
newvector at \(p\), in the sense of
Definition~\ref{def:RS-automorphic-vector}.
For every \(f\in C(X)\), one has
\begin{equation}
 \int_X f\bigl(|\Phi|^2-\Ep(|\Phi|^2)\bigr)\dd\mu
 \longrightarrow0.
 \label{eq:global}
\end{equation}
\end{theorem}

Theorem~\ref{thm:global} is proved at the end of
Section~\ref{sec:reduction}. Here we make some remarks.

\begin{remark} In our theorem \ref{thm:global} no auxiliary Hecke eigenfunction hypothesis is imposed away
from \(p\) and there is no additional restriction on the archimedean
spectral support. Nelson's \(p\)-adic QUE theorem
\cite[Definitions~11--12 and Theorem~17]{Nelson-microlocal}
imposes auxiliary Hecke eigenfunction conditions.
The possibility of replacing irreducibility under the algebra
generated by \(G\) and the auxiliary Hecke operators
with irreducibility under \(G\) alone is explicitly
discussed in \cite[Remark~31]{Nelson-microlocal}.
Here our main theorem uses only the latter local irreducibility
condition, together with the stated local representation
and newvector hypotheses.
\end{remark}

\begin{remark} 
As the archimedean analogue, Brooks--Lindenstrauss
\cite[Corollary~1.4]{BL-one-Hecke}
prove QUE for joint eigenfunctions of the Laplacian and
a single fixed Hecke operator on the compact congruence
hyperbolic surfaces considered there.
For the compact locally symmetric spaces associated with
prime-degree division algebras over \(\mathbb Q\),
Shem-Tov \cite[Theorem~1.4]{ShemTov-one-place}
refines the results of Silberman--Venkatesh
\cite{SV-division} by requiring Hecke eigenfunction
conditions at only one fixed finite place.
The general archimedean QUE problem without auxiliary
Hecke hypotheses remains open, even for compact arithmetic
hyperbolic surfaces.
\end{remark}

Let \(\nu_D:\bG(\A)\to C_D\) be the group homomorphism induced
by the reduced norm (see Section~\ref{sec:norm-factor}).
For a unitary Hecke character \(\chi\) of
\(\Q^\times\backslash\A^\times\) with \(\chi^d=1\), write
\(\omega_\chi=\chi\circ\Nrd\) for the character of
\(\bG(\A)\). It is well defined on \(\PGL_1(D)(\A)\), since
reduced norm sends scalar multiplication to a \(d\)-th power.

\begin{corollary}
\label{cor:haar-intro}
Under the hypotheses of Theorem~\ref{thm:global}, put
\(n=a(\pi_\Phi)=2dk\) for each vector \(\Phi\) in the family.
Suppose that each vector satisfies at least one of the following two conditions:
\begin{enumerate}[label=\textup{(P\arabic*)},ref=\textup{(P\arabic*)}]
\item The vector \(\Phi\) lies in an irreducible global automorphic
 representation \(\Pi\subset L^2(X,\mu)\), and for every nontrivial
 unitary Hecke character
 $\chi$ with $\chi^d=1$,
\(
 \Pi\not\simeq\Pi\otimes\omega_\chi.
\)
\item The vector \(\Phi\) is fixed by a compact open subgroup
\(K^{(p)}=\prod_{\ell\ne p}K_\ell\), where \(\ell\) runs over
the finite primes distinct from \(p\), such that
\(\nu_D(H_nK^{(p)})=C_D\).
\end{enumerate}
Then \(\Ep(|\Phi|^2)=1\), and, for every \(f\in C(X)\),
\[
 \int_X f|\Phi|^2\dd\mu\longrightarrow\int_X f\dd\mu.
\]
\end{corollary}

Section~\ref{sec:haar-consequences} proves the corollary.
The local hypothesis encompasses several types of representations.
Under the explicit conditions in Section~\ref{sec:families}, the
class \(\mathscr R_d(k)\) includes separated equal-conductor principal
series, unramified minimax supercuspidal representations, and mixed
parabolic inductions
(Corollaries~\ref{cor:principal}, \ref{cor:minimax}, and \ref{cor:mixed}).
These cases are treated by a common construction based on a regular
semisimple parameter. Proposition~\ref{prop:nonempty} also exhibits
automorphic families of arbitrarily large depth within the class,
with any fixed away-from-\(p\) finite level, when \(d\ge3\) and
\(p\nmid d\).

\subsection{Mass transfer and expanding root-group symmetry}
Every compact group is equipped with Haar probability. For a compact
subgroup \(H\) of an acting group, write
\begin{equation*}
 P_Hf(x)=\int_H f(xh)\dd h,\qquad
 P_Hv=\int_H\pi(h)v\dd h
\end{equation*}
on functions and on a unitary representation \(\pi\), respectively.
In both cases \(P_H\) is the projection onto the \(H\)-invariant
subspace. Hilbert-space inner products are linear in the first
variable.

Recall the subgroups \(H_r\) from \eqref{eq:compact-subgroups}. For an irreducible unitary generic representation \(\pi\) of conductor
exponent \(n=a(\pi)\ge1\), let \(v_{\new}\) be its unit standard
newvector. Newform theory gives
\(
 \pi^{H_n}=\C v_{\new};
\)
indeed \(H_n=\OO^\times K_1(p^n)\), where
\[
 K_1(p^n)=
 \{g\in K:g_{di}\in p^n\OO\ (i<d),\
               g_{dd}\equiv1\pmod{p^n}\},
\]
and the central character is trivial \cite{Humphries,JPSS}.
For \(1\le r\le n\), put
\begin{equation}
 V_r(\pi)=\Span\{\pi(h)v_{\new}:h\in H_r\}.
 \label{eq:compact-orbit}
\end{equation}
We write \(V_r\) when \(\pi\) is fixed. Let \(E_{ij}\) denote the standard matrix units, and define
\begin{equation}
 u(t)=1+tE_{1d},\qquad
 U=\{u(t):t\in F\},\qquad
 U_k=\{u(t):t\in p^{-k}\OO\}\quad(k\ge0).
 \label{eq:root-groups}
\end{equation}

\begin{theorem}
\label{thm:invariant-vector}
Let \(d\ge2\), \(\pi\in\mathscr R_d(k)\), and \(n=2dk\).
There are a unit vector \(w\) and a unitary character \(\chi\) of
\(U_k\) such that
\begin{equation*}
 w\in V_r\quad(1\le r\le n-k),\qquad
 \pi(u)w=\chi(u)w\quad(u\in U_k).
\end{equation*}
For \(d\ge3\), the character \(\chi\) is trivial.
\end{theorem}

The construction uses explicit matrix coefficients and character
projections.

On the global side, arithmetic unipotent measure classification,
together with adelic smoothing, gives the following uniform
convergence on continuous functions.

\begin{proposition}
\label{thm:uniform-UE}
For \(\bG=\PGL_1(D)\) as in Theorem~\ref{thm:global},
\[
 \norm{P_{U_k}f-\Ep f}_\infty\longrightarrow0
 \qquad(k\to\infty)
\]
for every \(f\in C(X)\).
\end{proposition}

Combining this convergence with compact mass transfer proves
Theorem~\ref{thm:global}. The argument does not require estimates
for global periods or subconvex bounds for \(L\)-functions.

\subsection{An abstract equidistribution criterion}

The mechanism admits a formulation in which the auxiliary compact
subgroup is attached to the local representation. This separates
the representation-theoretic task of constructing a suitable
vector from the dynamical task of controlling the corresponding
averages. We retain the general compact adelic setting introduced
above; the group \(\bG\) need not be a division form of prime degree
in the following criterion.

\begin{theorem}
\label{thm:abstract-equidistribution-method}
Let \(\Phi\in L^2(X,\mu)\) vary through unit
\(\mathscr R_d(k)\)-automorphic newvectors with \(k\to\infty\).
Put \(\pi=\pi_\Phi\) and \(n=a(\pi)=2dk\), and let
\(U_\pi\subset G^+\) be a compact subgroup.
All limits below are taken along this family.
Assume that:
\begin{enumerate}[label=\textup{(H\arabic*)},ref=\textup{(H\arabic*)}]
\item\label{hyp:local}
There are an integer \(r=r(\pi)\) with \(1\le r<n\) and
\(r\to\infty\), a unit vector \(w\in V_r(\pi)\), and a unitary
character \(\chi\) of \(U_\pi\) such that
\[
 \pi(u)w=\chi(u)w\qquad(u\in U_\pi).
\]
\item\label{hyp:dynamical}
For every \(f\in C(X)\),
\[
 \norm{P_{U_\pi}f-\Ep f}_\infty\longrightarrow0.
\]
\end{enumerate}
Then, for every \(f\in C(X)\),
\begin{equation*}
 \int_X f\bigl(|\Phi|^2-\Ep(|\Phi|^2)\bigr)\dd\mu
 \longrightarrow0.
\end{equation*}
\end{theorem}

The auxiliary subgroups in this criterion need not form a nested
family. In Theorem~\ref{thm:global}, take \(n=2dk\), \(r=n-k\), and
\(U_\pi=U_k\). Theorem~\ref{thm:invariant-vector} and
Proposition~\ref{thm:uniform-UE} supply the two hypotheses.

\paragraph{Organization.}
Section~\ref{sec:reduction} establishes the compact mass-transfer
identity, proves Theorem~\ref{thm:abstract-equidistribution-method}, and deduces
Theorem~\ref{thm:global} from the two inputs Proposition~\ref{thm:uniform-UE} and Theorem~\ref{thm:invariant-vector}.
Section~\ref{sec:dynamics} proves Proposition~\ref{thm:uniform-UE},
identifies the invariant factor through reduced norm, and derives
the self-twist and level criteria for Haar equidistribution.
Section~\ref{sec:types} proves theorem~\ref{thm:invariant-vector}, constructs the auxiliary vector in
Theorem~\ref{thm:invariant-vector}. Section~\ref{sec:families} records
the local families and their automorphic occurrence.

\section{Mass transfer and the global reduction}\label{sec:reduction}

\subsection{Compact mass transfer}\label{sec:compact}

We first establish the mass identity used in the reduction by Schur
averaging and the uniqueness of the newvector.

\begin{proposition}\label{prop:mass}
Let \(H\) be compact and let \(V\) be a finite-dimensional irreducible
unitary \(H\)-module. For unit vectors \(v,w\in V\) and an isometric
\(H\)-equivariant map \(\iota:V\to L^2(Y,\nu)\) into a
measure-preserving \(H\)-space,
\[
 P_H|\iota(v)|^2=P_H|\iota(w)|^2
 \quad\text{in }L^1(Y,\nu).
\]
\end{proposition}

\begin{proof}
For a unit vector \(z\in V\), let
\(\mathcal Q_z(\xi)=\pair{\xi}{z}z\) be the rank-one orthogonal
projection. Schur's lemma and the trace give
\[
 \int_H\pi(h)\mathcal Q_z\pi(h)^{-1}\dd h
   =\frac{1}{\dim V}\operatorname{Id}_V.
\]
For a bounded measurable function \(f\) on \(Y\), pair this identity
with \(\iota^*M_f\iota\), where \(M_f\) denotes multiplication by
\(f\). Equivariance and invariance of \(\nu\) identify the resulting
trace with \(\int_Y fP_H|\iota(z)|^2\dd\nu\).
It is independent of \(z\). Taking \(z=v,w\) and varying \(f\)
proves the assertion.
\end{proof}

\begin{proposition}\label{thm:local}
Let \(\pi\) be an irreducible unitary generic representation of \(G\)
with conductor exponent \(n\ge1\), and let \(1\le r\le n\).
For every unit vector \(w\in V_r\) and every isometric
\(G\)-equivariant map \(\iota:\pi\to L^2(Y,\nu)\), where \(G\) acts
measure preservingly on \((Y,\nu)\), one has
\begin{equation*}
 P_{H_r}|\iota(v_{\new})|^2=P_{H_r}|\iota(w)|^2
 \quad\text{in }L^1(Y,\nu).
\end{equation*}
\end{proposition}

\begin{proof}
Put \(v=v_{\new}\).
For \(1\le r\le n\), the space \(V_r\) in \eqref{eq:compact-orbit}
is a finite-dimensional irreducible \(H_r\)-module.
Finite dimensionality follows from \([H_r:H_n]<\infty\).
For irreducibility, decompose \(V_r\) orthogonally into irreducible
\(H_r\)-summands. The projection of \(v\) onto each summand is
\(H_n\)-fixed. Since \(\pi^{H_n}=\C v\), at most one projection is
nonzero; cyclicity of \(v\) excludes all remaining summands.

Apply Proposition~\ref{prop:mass} to the irreducible \(H_r\)-module
\(V_r\), with its unit vectors \(v_{\new}\) and \(w\).
\end{proof}

\subsection{The global reduction}

Define the compact subgroup
\[
 Q=\left\{\begin{pmatrix}A&b\\0&z\end{pmatrix}:
       A\in\GL_{d-1}(\OO),\ b\in\OO^{d-1},\
       z\in\OO^\times\right\},
\]
again using the same notation for its image in \(G\).
Every standard newvector considered here is \(Q\)-fixed.
Moreover,
\begin{equation}
 H_r=QK_r,\qquad P_{H_r}=P_{K_r}P_Q=P_QP_{K_r}.
 \label{eq:parahoric-factorization}
\end{equation}
For the group identity, write an element of \(H_r\) as
\[
 \begin{pmatrix}A&b\\c&z\end{pmatrix}
 =
 \begin{pmatrix}A-bz^{-1}c&b\\0&z\end{pmatrix}
 \begin{pmatrix}I_{d-1}&0\\z^{-1}c&1\end{pmatrix}.
\]
The second factor belongs to \(K_r\). The averaging identity follows
because \(K_r\) is normal in \(H_r\).

Normality of \(G^+\) in \(\bG(\A)\) implies
\begin{equation}
 \Ep R(g)=R(g)\Ep\quad(g\in\bG(\A)).
 \label{eq:Ep-commutation}
\end{equation}
Indeed, right translation preserves the invariant sigma-algebra and
\(\mu\), so uniqueness of conditional expectation gives this identity.
In particular, \(\Ep\) commutes with every compact-group average.

\begin{proof}[Proof of Theorem~\ref{thm:abstract-equidistribution-method}]
By Definition~\ref{def:RS-automorphic-vector}, there is an isometric
\(G\)-equivariant embedding \(\iota:\pi\to L^2(X,\mu)\) with
image \(\mathcal H_\Phi\) such that \(\iota(v_{\new})=\Phi\).
Indeed, identify a unitary model of \(\pi=\pi_\Phi\) with
\(\mathcal H_\Phi\), and use \(\pi^{H_n}=\C v_{\new}\) to
normalize the phase. No global irreducible representation or
global tensor-product factorization is needed. Put
\[
 \rho=|\Phi|^2,\qquad
 \rho_w=|\iota(w)|^2,\qquad
 \Delta=\rho-\Ep\rho.
\]
The functions \(\rho\) and \(\rho_w\) are probability densities.
Fix \(r_0\ge1\) and first take \(f\in C(X)\) with \(P_{K_{r_0}}f=f\).
For all sufficiently large \(n\), one has \(r_0\le r<n\), so
\(w\in V_r(\pi)\subset V_{r_0}(\pi)\).
Proposition~\ref{thm:local} gives
\[
 P_{H_{r_0}}\rho=P_{H_{r_0}}\rho_w.
\]
Since \(\Delta\) is \(Q\)-invariant,
\eqref{eq:parahoric-factorization}, the self-adjointness of compact
averaging, and \eqref{eq:Ep-commutation} yield
\begin{align*}
 \int_X f\Delta\dd\mu
 &=\int_X (P_{H_{r_0}}f)\Delta\dd\mu \notag\\
 &=\int_X(P_{H_{r_0}}f)(\rho_w-\Ep\rho_w)\dd\mu \notag\\
 &=\int_X \rho_w\bigl(P_{H_{r_0}}f-\Ep P_{H_{r_0}}f\bigr)\dd\mu.
\end{align*}
By \ref{hyp:local}, the density \(\rho_w\) is \(U_\pi\)-invariant.
Since \(U_\pi\subset G^+\), the last expression equals
\[
 \int_X \rho_w
 \bigl(P_{U_\pi}P_{H_{r_0}}f-\Ep P_{H_{r_0}}f\bigr)\dd\mu.
\]
Consequently,
\begin{equation*}
 \left|\int_X f\Delta\dd\mu\right|
 \le
 \norm{P_{U_\pi}P_{H_{r_0}}f-\Ep P_{H_{r_0}}f}_\infty
 \longrightarrow0
 \label{eq:transfer-bound}
\end{equation*}
by \ref{hyp:dynamical}, applied to the fixed continuous function
\(P_{H_{r_0}}f\).

For an arbitrary \(f\in C(X)\), the functions \(P_{K_{r_0}}f\) converge
uniformly to \(f\) as \(r_0\to\infty\). Since
\(\norm{\Delta}_1\le2\),
\[
 \left|\int_X(f-P_{K_{r_0}}f)\Delta\dd\mu\right|
 \le2\norm{f-P_{K_{r_0}}f}_\infty.
\]
First let \(n\to\infty\) with \(r_0\) fixed, and then let \(r_0\to\infty\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:global}]
Take
\[
 n=2dk,\qquad r=n-k,\qquad U_\pi=U_k.
\]
Theorem~\ref{thm:invariant-vector} supplies \ref{hyp:local}, and
Proposition~\ref{thm:uniform-UE} supplies \ref{hyp:dynamical}.
The abstract criterion gives \eqref{eq:global}.
\end{proof}

\section{Adelic dynamics and the invariant factor}
\label{sec:dynamics}

We retain the notation of Section~1. The first three subsections
prove Proposition~\ref{thm:uniform-UE}: adelic smoothing relates
\(\Ep\) to continuous functions and invariant probability measures,
and arithmetic unipotent measure classification supplies rigidity.
We then specialize to \(\PGL_1(D)\), describe the invariant factor
arithmetically, and deduce criteria for Haar equidistribution.

\subsection{Adelic smoothing}\label{sec:adelic-smoothing}

Choose Haar measure on \(\bG(\A)\) compatible with \(\mu(X)=1\).
For \(b\in C(\bG_c(\A))\), define the integrated right action
\[
 R(b)h(x)=\int_{\bG(\A)}b(g)h(xg)\dd g.
\]

\begin{lemma}\label{lem:adelic-smoothing}
For \(b\in C_c(\bG(\A))\), the operator
\[
 R(b):L^2(X,\mu)\longrightarrow C(X)
\]
is compact, where \(C(X)\) carries the supremum norm.
\end{lemma}

\begin{proof}
The integral kernel is
\[
 K_b(x,y)=\sum_{\gamma\in\bG(\Q)}
               b(\widetilde x^{-1}\gamma\widetilde y),
\]
where \(\widetilde x,\widetilde y\in\bG(\A)\) represent \(x,y\).
The sum is independent of these choices. On relatively compact
neighborhoods of the representatives, a nonzero summand requires
\(\gamma\) to lie in the intersection of \(\bG(\Q)\) with a fixed
compact subset of \(\bG(\A)\). This intersection is finite.
The sum is therefore locally finite and continuous upstairs, and
descends to a continuous kernel on \(X\times X\).

Since \(X\) is compact, Cauchy--Schwarz gives
\[
 \sup_{\norm{h}_2\le1}\norm{R(b)h}_\infty
 \le\sup_{x\in X}\norm{K_b(x,\cdot)}_2<\infty,
\]
and
\[
 \sup_{\norm{h}_2\le1}
 |R(b)h(x)-R(b)h(x')|
 \le\norm{K_b(x,\cdot)-K_b(x',\cdot)}_2.
\]
The right side tends to zero as \(x'\to x\), uniformly in \(x\).
Thus the image of the unit ball is bounded and equicontinuous.
The assertion follows from Arzel\`a--Ascoli.
\end{proof}

By \eqref{eq:Ep-commutation}, the conditional expectation also
commutes with the integrated action:
\[
 \Ep R(b)=R(b)\Ep\qquad(b\in C(\bG(\A))).
\]

\begin{proposition}[Continuity of the invariant factor]
\label{prop:continuous-expectation}
For every \(f\in C(X)\), the conditional expectation \(\Ep f\)
has a unique continuous representative. On these representatives,
\(\Ep:C(X)\to C(X)\) is a positive contraction, and \(\Ep f\) is
\(G^+\)-invariant everywhere.
\end{proposition}

\begin{proof}
Choose nonnegative \(b_i\in C_c(\bG(\A))\) of integral one
forming an approximate identity. Then \(R(b_i)f\to f\) uniformly
for every \(f\in C(X)\). The functions \(F_i=R(b_i)\Ep f=\Ep R(b_i)f\).
have continuous representatives by Lemma~\ref{lem:adelic-smoothing}.
The \(L^\infty\)-contraction property of conditional expectation gives
\[
 \norm{F_i-\Ep f}_{L^\infty(\mu)}
 \le\norm{R(b_i)f-f}_\infty\longrightarrow0.
\]
The essential supremum and supremum norms agree on continuous
functions because \(\mu\) has full support. Hence \((F_i)\) is
uniformly Cauchy, and its uniform limit is the required representative.
Positivity and contractivity follow from the corresponding
measure-theoretic properties. For \(u\in G^+\), the continuous
function \(R(u)\Ep f-\Ep f\) vanishes almost everywhere, and therefore
everywhere. Full support also gives uniqueness.
\end{proof}

\begin{corollary}
\label{cor:invariant-measure-identity}
If \(\nu\) is a \(G^+\)-invariant Borel probability measure on \(X\),
then
\begin{equation}
 \nu(f)=\nu(\Ep f)\qquad(f\in C(X)).
 \label{eq:invariant-measure-identity}
\end{equation}
\end{corollary}

\begin{proof}
For nonnegative \(b\in C_c(\bG(\A))\) of integral one, define
\(\nu_b(f)=\nu(R(b)f)\).
Lemma~\ref{lem:adelic-smoothing} supplies a continuous density
\[
 q_b(y)=\int_XK_b(x,y)\dd\nu(x),\qquad
 \nu_b(f)=\int_X f q_b\dd\mu.
\]
Normality of \(G^+\) in \(\bG(\A)\) preserves invariance under
smoothing. Indeed, for \(u\in G^+\),
\[
 \begin{aligned}
 \nu_b(R(u)f)
 &=\int_{\bG(\A)}b(g)\,
       \nu\bigl(R(gug^{-1})R(g)f\bigr)\dd g\\
 &=\int_{\bG(\A)}b(g)\,\nu(R(g)f)\dd g
 =\nu_b(f).
 \end{aligned}
\]
Thus \(q_b\in L^2(X,\mu)^{G^+}\), and orthogonal projection gives
\(\nu_b(f-\Ep f)=0\).
Letting \(b\) run through an approximate identity and using the continuity of
\(f-\Ep f\) proves \eqref{eq:invariant-measure-identity}.
\end{proof}

\subsection{Uniform single-root averages}

With additive Haar measure normalized by \(\vol(\OO)=1\), the
averages from \eqref{eq:root-groups} are
\[
 P_{U_k}f(x)=p^{-k}\int_{p^{-k}\OO}f(xu(t))\dd t.
\]

\begin{hypothesis}\label{hyp:D}
Every \(U\)-invariant Borel probability measure on \(X\) is
\(G^+\)-invariant.
\end{hypothesis}

\begin{lemma}\label{lem:uniform-UE}
Under Hypothesis~\ref{hyp:D}, for every \(f\in C(X)\),
\[
 \norm{P_{U_k}f-\Ep f}_\infty\longrightarrow0
 \qquad(k\to\infty).
\]
\end{lemma}

\begin{proof}
Suppose otherwise. There are \(\varepsilon>0\), integers
\(k_j\to\infty\), and points \(x_j\in X\) such that
\[
 |P_{U_{k_j}}f(x_j)-\Ep f(x_j)|\ge\varepsilon.
\]
Let
\[
 \nu_j=\int_{U_{k_j}}\delta_{x_ju}\dd u,
\]
Compactness and metrizability of \(X\) give a weakly convergent
subsequence of these probability measures, with probability limit
\(\nu\). Every fixed \(u\in U\) lies in \(U_{k_j}\) for all sufficiently
large \(j\), so Haar invariance implies that \(\nu\) is \(U\)-invariant.
By Hypothesis~\ref{hyp:D}, it is \(G^+\)-invariant.
Corollary~\ref{cor:invariant-measure-identity} therefore gives
\(\nu(f-\Ep f)=0\).
On the other hand, continuity and \(G^+\)-invariance of \(\Ep f\)
imply
\[
 P_{U_{k_j}}f(x_j)-\Ep f(x_j)
 =\nu_j(f-\Ep f)\longrightarrow0,
\]
a contradiction.
\end{proof}

\subsection{Arithmetic verification of rigidity}

We use the arithmetic form of unipotent measure classification
\cite{MT,Tomanov}, in the formulation of
\cite[Definition 4.1 and Theorem 4.1]{Guilloux}.

\begin{theorem}
\label{thm:arithmetic-input}
Let \(\mathcal S\) be a finite set of places of \(\Q\) containing
\(\infty\), put \(\Q_{\mathcal S}=\prod_{v\in\mathcal S}\Q_v\),
and let \(\mathbf L\) be a linear algebraic \(\Q\)-group.
Let \(\Lambda\) be an \(\mathcal S\)-arithmetic lattice in
\(L_{\mathcal S}=\prod_{v\in\mathcal S}\mathbf L(\Q_v)\).
Let \(V\subset L_{\mathcal S}\) be generated by one-parameter
unipotent subgroups. Every \(V\)-invariant, \(V\)-ergodic probability
measure on \(\Lambda\backslash L_{\mathcal S}\) is homogeneous:
it is the invariant probability on a translated orbit associated
with a finite-index subgroup of \(\mathbf P(\Q_{\mathcal S})\),
for a rational subgroup \(\mathbf P\subset\mathbf L\) of class
\(\mathcal F\).
Here class \(\mathcal F\) means that the local unipotent elements
generate a Zariski-dense subgroup.
\end{theorem}

In characteristic zero a class-\(\mathcal F\) group is connected:
every unipotent element lies in the algebraic identity component.
In particular, a nontrivial torus is not of class \(\mathcal F\).

The second input is the rational subgroup restriction of
Garibaldi--Gille \cite[Proposition 4.1 and Lemma 2.4]{GG}.

\begin{theorem}
\label{thm:prime-subgroup-input}
If \(D/\Q\) is a central division algebra of prime degree, every
proper nontrivial connected \(\Q\)-subgroup of \(\PGL_1(D)\) is a torus.
\end{theorem}

The cited result is stated for \(\SL_1(D)\); the adjoint version
follows by taking the identity component of the inverse image under
the central isogeny \(\SL_1(D)\to\PGL_1(D)\).

\begin{proposition}\label{prop:prime-rigidity}
Suppose that every proper nontrivial connected \(\Q\)-subgroup of
\(\bG\) is a torus. Then Hypothesis~\ref{hyp:D} holds.
\end{proposition}

\begin{proof}
Let \(\nu\) be a \(U\)-invariant probability measure on \(X\).
Fix a compact open subgroup
\(K^{(p)}\subset\bG(\A_f^{(p)})\), where \(\A_f^{(p)}\)
denotes the finite adeles away from \(p\), and let
\(\nu_{K^{(p)}}\) be the pushforward of \(\nu\) to
\(
 Y=X/K^{(p)}.
\)
Set \(S=\{\infty,p\}\) and
\(G_S=\bG(\R)\times\bG(F)\).

The right action of \(G_S\) on \(Y\) has open orbits.
Indeed, under the decomposition
\(
 \bG(\A)=G_S\times\bG(\A_f^{(p)}),
\)
the orbit through \(\bG(\Q)(1,t)K^{(p)}\) is the image of
the open set \(G_S\times tK^{(p)}\), and the quotient map
to \(Y\) is open. Since \(Y\) is compact, there are only
finitely many such orbits. Each orbit is open and closed,
and hence compact.

The stabilizer of \(\bG(\Q)(1,t)K^{(p)}\) is
\[
 \Gamma_t
 =
 \{\gamma_S:
       \gamma\in\bG(\Q),\
       \gamma_f^{(p)}\in tK^{(p)}t^{-1}\}
 \subset G_S.
\]
This is an \(S\)-arithmetic subgroup of \(G_S\).
It is discrete because \(\bG(\Q)\) is closed and discrete
in \(\bG(\A)\).
Thus \(Y\) is a finite disjoint union of compact
\(S\)-arithmetic quotients \(\Gamma_t\backslash G_S\),
each of which is \(U\)-invariant.

On each orbit of positive \(\nu_{K^{(p)}}\)-mass,
normalize the restricted measure and take its
\(U\)-ergodic decomposition.
Theorem~\ref{thm:arithmetic-input} associates to each
ergodic component a rational subgroup \(\mathbf P\)
of class \(\mathcal F\). Such a subgroup is connected
and cannot be a nontrivial torus. It cannot be trivial
either.
The subgroup assumption therefore forces
\(\mathbf P=\bG\).

Every finite-index subgroup of \(G_S\) contains
\(\{1\}\times G^+\). Every root subgroup has finite-index intersection with \(H\). Since it is isomorphic to the divisible abelian group \((F,+)\), it has no proper finite-index subgroup and is therefore contained in \(H\). The root subgroups generate \(G^+\). These root subgroups generate
\(G^+\), proving the assertion. Consequently, every ergodic component, and hence
\(\nu_{K^{(p)}}\), is \(G^+\)-invariant.

Finally, for every \(f\in C(X)\), averaging over
shrinking compact open subgroups away from \(p\) gives
\[
 \|P_{K^{(p)}}f-f\|_\infty\longrightarrow0.
\]
The \(G^+\)-invariance of \(\nu_{K^{(p)}}\) implies
\[
 \nu\bigl(R(g)P_{K^{(p)}}f\bigr)
 =
 \nu\bigl(P_{K^{(p)}}f\bigr)
 \qquad(g\in G^+).
\]
Passing to the uniform limit shows that
\(\nu(R(g)f)=\nu(f)\) for every \(g\in G^+\).
Thus \(\nu\) is \(G^+\)-invariant, proving
Hypothesis~\ref{hyp:D}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:uniform-UE}]
Combine Theorem~\ref{thm:prime-subgroup-input},
Proposition~\ref{prop:prime-rigidity}, and Lemma~\ref{lem:uniform-UE}.
\end{proof}

\subsection{Arithmetic description of the invariant factor}
\label{sec:norm-factor}

In this subsection let \(D/\Q\) be a central division algebra of
degree \(d\ge2\), split at \(p\), and take \(\bG=\PGL_1(D)\).
The identification of the factor does not require \(d\) to be prime.
Put
\[
 \A_D^\times=\Nrd(D^\times(\A)),\qquad
 \Q_D^\times=\Nrd(D^\times(\Q)),\qquad
 C_D=\A_D^\times/\bigl(\Q_D^\times(\A^\times)^d\bigr).
\]
Reduced norm, taken on adelic lifts to \(D^\times\), defines
\[
 \nu_D:\bG(\A)\longrightarrow C_D,\qquad
 q:X\longrightarrow C_D,\quad q([g])=\nu_D(g).
\]
Both maps are well defined because \(\Nrd(z)=z^d\) for a scalar
\(z\), and \(\nu_D\) is trivial on \(\bG(\Q)\).

\begin{proposition}\label{prop:norm-factor}
The following statements hold:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
 \item \label{item:norm-factor-model}
 The group \(C_D\) is compact and abelian and let \(\mu_D = \mu_{C_D}\) be the probability Haar measure. There are natural
 topological isomorphisms
 \begin{equation}
  C_D\simeq\Q^\times\backslash\A^\times/(\A^\times)^d
  \simeq\widehat\Z^{\,\times}/(\widehat\Z^{\,\times})^d.
  \label{eq:norm-factor-model}
 \end{equation}
 \item \label{item:norm-orbit-closure}
 For every \(x\in X\),
 \begin{equation}
  \overline{xG^+}=q^{-1}(q(x)).
  \label{eq:norm-orbit-closure}
 \end{equation}
 \item \label{item:norm-invariant-space}
 One has
 \begin{equation}
  L^2(X,\mu)^{G^+}=q^*L^2(C_D,\mu_D).
  \label{eq:norm-invariant-space}
 \end{equation}
 \item 
 Let \(\Phi\) vary as in Theorem~\ref{thm:global}. Then
\begin{equation}
 |\Phi|^2 \mu \Longrightarrow\mu
 \quad\Longleftrightarrow\quad
 q_*(|\Phi |^2 \mu )\Longrightarrow \mu_D.
 \label{eq:haar-factor-equivalence}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Local reduced norms are surjective at every finite place. For example,
the unit norms come from a maximal unramified subfield of the local
division algebra, and a division-algebra uniformizer supplies valuation
one; the matrix case follows by taking diagonal matrices. At the real
place the image is \(\R^\times\) in the split case and
\(\R_{>0}\) otherwise. The Hasse--Maass--Schilling norm theorem
\cite[Theorem 2]{GS-norms} gives
\(\Q_D^\times=\Q^\times\) or \(\Q_{>0}\), respectively.
Consequently inclusion of \(\A_D^\times\) into \(\A^\times\)
induces the first isomorphism in \eqref{eq:norm-factor-model}.
In the nonsplit real case, \(d\) is even: every idele class has a
representative positive at infinity, and an equality between two such
representatives modulo a rational number and an adelic \(d\)-th
power necessarily uses a positive rational number.

The usual normalization of finite valuations and the real sign gives
\(\Q^\times\backslash\A^\times\simeq
\R_{>0}\times\widehat\Z^{\,\times}\). Taking \(d\)-th powers
is surjective on \(\R_{>0}\), proving the second isomorphism.
In particular \(C_D\) is a compact Hausdorff abelian group. 

Write \(\widetilde{\bG}=\SL_1(D)\), and let
\(\iota:\widetilde{\bG}\to\bG\) be the central isogeny.
Matching reduced norms and then dividing a lift by an adelic scalar
shows that
\(
 L:=\ker\nu_D
   =\bG(\Q)\,\iota\bigl(\widetilde{\bG}(\A)\bigr).
\)
This is a closed normal subgroup of \(\bG(\A)\).
The group \(\widetilde{\bG}\) is simply connected and absolutely
almost simple, and its \(p\)-adic points are noncompact. Strong
approximation away from \(p\) therefore gives
\(
 \overline{\widetilde{\bG}(\Q)
             \widetilde{\bG}(\Q_p)}
       =\widetilde{\bG}(\A)
\)
\cite[Theorem 2.3]{Rapinchuk-SA}. Since
\(\iota(\widetilde{\bG}(\Q_p))=G^+\), it follows that
\(\overline{\bG(\Q)G^+}=L\). Normality of \(G^+\) in
\(\bG(\A)\) now identifies the orbit closure through \([g]\)
with \(\bG(\Q)\backslash Lg\), which is precisely its \(q\)-fiber.

A continuous \(G^+\)-invariant function is constant on these
fibers, so it is a continuous pullback from \(C_D\). For an arbitrary
\(h\in L^2(X,\mu)^{G^+}\), use the approximate identity from
Section~\ref{sec:adelic-smoothing}. The functions \(R(b_i)h\) are continuous,
\(G^+\)-invariant, and converge to \(h\) in \(L^2\).
Equivariance of \(q\) and surjectivity of \(\nu_D\) make
\(q_*\mu\) a translation-invariant probability measure on \(C_D\),
so uniqueness of Haar probability gives \(q_*\mu=\mu_D\).
Thus \(q^*:L^2(C_D,\mu_D)\to L^2(X,\mu)\) is an isometry,
and its image is closed. This proves \eqref{eq:norm-invariant-space}.

For \(f\in C(X)\), write \(\Ep f=F_f\circ q\), where
\(F_f\in C(C_D)\), using Propositions~\ref{prop:continuous-expectation}
and~\ref{prop:norm-factor}. The main theorem gives
\[
 \int _X f|\Phi |^2 \dd \mu = q_* (|\Phi |^2 \mu )(F_f)+o_f(1).
\]
If the pushforwards converge to \(\mu_D\), the right side tends
to \(\mu(\Ep f)=\mu(f)\). The converse follows from continuity
of \(q\). This proves \eqref{eq:haar-factor-equivalence}.
\end{proof}

\begin{remark}[Fiber averages and finite level]\label{rem:norm-fibers}
Each fiber \(X_c=q^{-1}(c)\) is a compact homogeneous space for
the closed normal subgroup \(L\) in the proof. This subgroup is
unimodular, as is \(\bG(\A)\). Let \(\mu_c\) be
its normalized invariant measure. Disintegration of Haar measure gives
\[
 \Ep f(x)=\int_{X_{q(x)}}f\dd\mu_{q(x)}\quad(f\in C(X)).
\]
The fiber integral is continuous in \(c\): translating a fixed fiber
identifies it with an integral of right translates of \(f\).
\end{remark}

\subsection{Consequences for Haar equidistribution}
\label{sec:haar-consequences}

We continue in the division-algebra setting of the preceding subsection.
Characters of \(C_D\) correspond, by \eqref{eq:norm-factor-model},
to unitary Hecke characters \(\chi\) with \(\chi^d=1\).
Write \(\omega_\chi=\chi\circ\Nrd\), viewed both as a character
of \(\bG(\A)\) and as a function on \(X\).

The next proposition explicitly assumes that the vector lies in a
single irreducible global automorphic representation. This assumption
is additional to local irreducibility in
Definition~\ref{def:RS-automorphic-vector}.

\begin{proposition}
\label{prop:self-twist-mass}
Let \(\Pi\subset L^2(X,\mu)\) be an irreducible global automorphic
representation, and let
\(\Phi\in\Pi\) be a unit vector. For every \(\chi\in\widehat C_D\),
\begin{equation}
 c_\chi(\Phi):=\int_X|\Phi|^2\overline{\omega_\chi}\dd\mu=0
 \quad\text{unless}\quad\Pi\simeq\Pi\otimes\omega_\chi.
 \label{eq:self-twist-support}
\end{equation}
If \(\Pi\) has no nontrivial such self-twist, then
\(q_*(|\Phi|^2\mu)=\mu _D\) and \(\Ep(|\Phi|^2)=1\).
\end{proposition}

\begin{proof}
Multiplication by \(\omega_\chi\) is unitary on \(L^2(X,\mu)\),
and its image of \(\Pi\) is an irreducible subrepresentation
equivalent to \(\Pi\otimes\omega_\chi\). Moreover we have
\(
 c_\chi(\Phi)=\pair{\Phi}{\omega_\chi\Phi}.
\)
Inequivalent irreducible unitary subrepresentations are orthogonal,
which proves \eqref{eq:self-twist-support}. If there is no nontrivial
self-twist, the pushforward of \(|\Phi|^2\mu\) has the same
Fourier coefficients as \(\mu_D\). Characters span a uniformly
dense subalgebra of \(C(C_D)\), so the two measures agree.
The conditional-expectation description in
Proposition~\ref{prop:norm-factor} then gives \(\Ep(|\Phi|^2)=1\).
\end{proof}
There is also a criterion expressed directly in terms of the level.
It needs no global irreducibility assumption and can apply even
when self-twists are present.

\begin{corollary}\label{cor:norm-level}
Let \(\Phi\in L^2(X,\mu)\) be a unit
\(\mathscr R_d(k)\)-automorphic newvector, put
\(n=a(\pi_\Phi)=2dk\), and suppose that \(\Phi\) is fixed by a compact open
\(K^{(p)}\subset\bG(\A_f^{(p)})\). If
\begin{equation}
 \nu_D\bigl(H_nK^{(p)}\bigr)=C_D,
 \label{eq:full-norm-level}
\end{equation}
then \(\Ep(|\Phi|^2)=1\). In particular, \eqref{eq:full-norm-level} holds if
\(K^{(p)}=\prod_{\ell\ne p}K_\ell\), where \(K_\ell\) is the
image in \(\bG(\Q_\ell)\) of the unit group of a maximal
\(\Z_\ell\)-order in \(D\otimes\Q_\ell\), with the standard
choice at almost all primes.
\end{corollary}

\begin{proof}
The measure \(|\Phi|^2\mu\) is invariant under
\(H_nK^{(p)}\). Equivariance of \(q\) therefore makes its
pushforward invariant under \(\nu_D(H_nK^{(p)})\).
Condition~\eqref{eq:full-norm-level} forces that pushforward to be
\(\mu_D\), and hence \(\Ep(|\Phi|^2)=1\).
For the stated example, the lifts of \(H_n\) to \(\GL_d(\Z_p)\)
have determinant image \(\Z_p^\times\). The unit group of a maximal
local order has reduced norm image \(\Z_\ell^\times\): in the
division case use its maximal unramified subfield, and in the matrix
case use a diagonal entry. Thus the norm image contains the image of
\(\widehat\Z^{\,\times}\), which is all of \(C_D\) by
\eqref{eq:norm-factor-model}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:haar-intro}]
For each \(\Phi\), apply Proposition~\ref{prop:self-twist-mass} to
the irreducible global representation supplied by \textup{(P1)},
or apply Corollary~\ref{cor:norm-level} directly to \(\Phi\) under
\textup{(P2)}. In either case \(\Ep(|\Phi|^2)=1\).
Theorem~\ref{thm:global} then gives the asserted convergence.
\end{proof}

\section{Regular semisimple types and the auxiliary vector}
\label{sec:types}

This section proves Theorem~\ref{thm:invariant-vector}. All matrix
computations take place in \(\GL_d(F)\), with representations inflated
from \(G\). We use the subgroups \(K\) and \(K_r\) from
\eqref{eq:compact-subgroups}.

\subsection{Intertwining and bounded matrix coefficients}

Let \(B\in M_d(\OO)\) have regular semisimple reduction \(\bar B\).
Then
\( E=F[B] \), \(\OO_E=\OO[B] \)
are respectively a product of unramified field extensions and its
maximal order. The \(E\)-module \(F^d\) has rank one. Put
\(
 J=\OO_E^\times K_k.
\)

\begin{lemma}\label{lem:slice}
Every \(B'\in B+p^kM_d(\OO)\) is conjugate by an element of \(K_k\)
to an element of \(B+p^k\OO_E\). Two elements of \(B+p^k\OO_E\)
that are conjugate in \(\GL_d(F)\) are equal.
\end{lemma}

\begin{proof}
The trace pairing on \(\OO_E\) is unimodular, since
\(\OO_E/\OO\) is finite \'etale. Hence
\(
 M_d(\OO)=\OO_E\oplus\mathfrak m,
\)
where \(\mathfrak m\) is the trace-orthogonal complement.
The map \(X\mapsto BX-XB\) is an automorphism of \(\mathfrak m\):
after an unramified splitting extension, its eigenvalues on this
summand are differences of distinct residual eigenvalues of \(B\).
More explicitly, suppose the current conjugate has the form
\(B_i=B+D_i+p^iY_i\), with \(D_i\in p^k\OO_E\) and
\(Y_i\in\mathfrak m\), where \(i\ge k\). Choose
\(X_i\in\mathfrak m\) such that
\(BX_i-X_iB\equiv-Y_i\pmod{p\mathfrak m}\), and put
\(u_i=1+p^iX_i\). Then
\[
 \begin{aligned}
 u_i^{-1}B_i u_i
 &\equiv B+D_i+p^i(Y_i+BX_i-X_iB)\\
 &\equiv B+D_i\pmod{p^{i+1}M_d(\OO)}.
 \end{aligned}
\]
Here the terms involving \(D_i\) have valuation at least \(i+k\),
and the quadratic error has valuation at least \(2i\); both are
at least \(i+1\). Decomposing the new error along
\(\OO_E\oplus\mathfrak m\) continues the induction. The product
\(u_ku_{k+1}\cdots\) converges in \(K_k\) and conjugates \(B'\)
into \(B+p^k\OO_E\), proving the first assertion.

For the second, pass to a common unramified splitting extension.
The common characteristic polynomial has a unique root with each
of its distinct residual roots. Both elements are congruent to \(B\)
modulo \(p\), so their components have the same residue labels and
are equal.
\end{proof}

For a character \(\theta\) of a subgroup \(H\subset\GL_d(F)\), define
\[
 I_{\GL_d(F)}(\theta)=
 \{g:\theta(h)=\theta(g^{-1}hg)\text{ for all }h\in H\cap gHg^{-1}\}.
\]

\begin{lemma}\label{lem:intertwining}
For \(\theta=\theta_{B,k}\),
\begin{equation}
 I_{\GL_d(F)}(\theta)=K_kE^\times K_k.
 \label{eq:intertwining}
\end{equation}
\end{lemma}

\begin{proof}
Put \(\mathfrak a=M_d(\OO)\) and \(\mathfrak l=p^k\mathfrak a\).
The intersection of the relevant congruence groups is
\(1+(\mathfrak l\cap g\mathfrak l g^{-1})\). Thus intertwining is
equivalent to
\[
 \psi\bigl(p^{-2k}\tr((B-gBg^{-1})Z)\bigr)=1
 \quad(Z\in\mathfrak l\cap g\mathfrak l g^{-1}).
\]
For the trace pairing relative to \(\psi\),
\[
 \mathfrak l^*=p^{-k}\mathfrak a,\qquad
 (\mathfrak l\cap g\mathfrak l g^{-1})^*
 =\mathfrak l^*+g\mathfrak l^*g^{-1}.
\]
Consequently,
\[
 B-gBg^{-1}\in p^k\mathfrak a+gp^k\mathfrak a g^{-1},
\]
so there are \(B_1,B_2\in B+p^k\mathfrak a\) with
\(B_1=gB_2g^{-1}\).
By Lemma~\ref{lem:slice}, choose \(u_i\in K_k\) such that
\(u_i^{-1}B_i u_i\in B+p^k\OO_E\). These two elements are equal,
and their common centralizer is \(E^\times\), since their reductions
generate \(\OO_E/p\OO_E\). Hence \(u_1^{-1}gu_2\in E^\times\).

Conversely, \(E^\times\) intertwines \(\theta\) by invariance of the
trace, and \(K_k\) stabilizes \(\theta\) under conjugation. This proves
\eqref{eq:intertwining}.
\end{proof}

\begin{lemma}\label{lem:bounded}
If \(g\in K_kE^\times K_k\) is conjugate to an element of \(K\),
then \(g\in J\).
\end{lemma}

\begin{proof}
Write \(g=u_1eu_2\), with \(u_i\in K_k\) and \(e\in E^\times\).
It is conjugate to \(eu\), where \(u=u_2u_1\in K_k\).
Write \(E=\prod_i E_i\) and \(e_i=p^{a_i}\varepsilon_i\), with
\(\varepsilon_i\in\OO_{E_i}^\times\).
In integral bases for the factors, \(eu=DV\), where \(D\) has
diagonal value \(p^{a_i}\) repeated \([E_i:F]\) times, and
\(V\in K\) reduces to the block-diagonal matrix for the
\(\varepsilon_i\).

Suppose \(a=\min_i a_i<0\), and let \(j\) be the total dimension
of the blocks with exponent \(a\).
In the coefficient of degree \(d-j\) of \(\det(T-eu)\), the principal
minor on these \(j\) coordinates has valuation exactly \(ja\).
Every other principal minor of size \(j\) has strictly greater
valuation, since its row-exponent sum is greater and its remaining
factor is integral. This coefficient therefore has negative
valuation, contrary to conjugacy to \(K\).
Thus every \(a_i\ge0\). Since \(\det g\) is a unit, all \(a_i\) vanish,
and \(e\in\OO_E^\times\).
\end{proof}

\begin{lemma}
\label{lem:coefficient}
If a unitary admissible representation \(\pi\) contains
\(\theta_{B,k}\), there are a unit vector \(e_0\) and a character
\(\lambda\) of \(J\) extending \(\theta_{B,k}\) such that
\(\pi(j)e_0=\lambda(j)e_0\).
For every \(g\) conjugate to an element of \(K\),
\begin{equation}
 \pair{\pi(g)e_0}{e_0}=
 \begin{cases}
  \lambda(g),&g\in J,\\
  0,&g\notin J.
 \end{cases}
 \label{eq:bounded-coefficient}
\end{equation}
\end{lemma}

\begin{proof}
The \(\theta_{B,k}\)-space is finite dimensional, since it is contained
in \(\pi^{K_{2k}}\), and is stable under the compact abelian group
\(\OO_E^\times\). Choose an eigenline for this group.
Together with the scalar \(K_k\)-action, it gives a character of
\(J\) extending \(\theta_{B,k}\); compare \cite[Lemma 8.12]{HN}.

If the matrix coefficient is nonzero, comparison of the actions of
\(K_k\cap gK_kg^{-1}\) on its two arguments shows that \(g\)
intertwines \(\theta_{B,k}\).
Lemmas~\ref{lem:intertwining} and~\ref{lem:bounded} then imply
\(g\in J\). On \(J\), the coefficient equals \(\lambda(g)\).
\end{proof}

\subsection{A translated compact coefficient}

Now let \(\pi\in\mathscr R_d(k)\), put \(n=2dk\), and write
\(s=d-1\). Choose \(e_0,\lambda\) as in Lemma~\ref{lem:coefficient}, Since $\OO^d$ is free of rank one over $\OO_E$, an integral cyclic basis
puts $B$ in companion form:
\begin{equation}\label{eq:companion}
  B_{i+1,i}=1 \quad (i<d), \qquad
  B_{i,d}=b_i \quad (i<d), \qquad
  B_{dd}=0, \qquad
  b_1\in \OO^\times,
\end{equation}
with all other entries zero. Conjugating the type by an element of
$K$, we may assume that $B$ has this form; we denote
the conjugated type and its eigenvector again by $(B,e_0)$. Set
\begin{equation}
 \begin{split}
 \Sigma&=\diag(p^{2k(d-1)},p^{2k(d-2)},\ldots,1),\\
 \kappa&=1-\sum_{i=2}^{s}(b_i/b_1)p^{2k(i-1)}E_{i1},\\
 t&=\kappa\Sigma^{-1},\qquad e'=\pi(t)e_0.
 \end{split}
 \label{eq:translated-vector}
\end{equation}
The sum defining \(\kappa\) is empty when \(d=2\).

\begin{proposition}[The sheared coefficient]\label{prop:sheared}
The coefficient of \(e'\) on \(K\) is
\begin{equation}
 \pair{\pi(g)e'}{e'}=\one_C(g)\chi_C(g),
 \label{eq:sheared-coefficient}
\end{equation}
where
\begin{equation}\label{eq:C-character}
\begin{gathered}
 C=\{g\in K:g_{ii}\equiv z_0\pmod{p^k},\ 
     g_{ij}\in p^{k+2k(i-j)}\OO\ (i>j),\ 
     z_0\in\OO^\times\},\\
 \chi_C(g)=\psi(b_1p^{-n}g_{d1}/z_0).
\end{gathered}
\end{equation}
The value of \(\chi_C\) is independent of the permissible choice
of \(z_0\).
\end{proposition}

\begin{proof}
First put \(e=\pi(\Sigma^{-1})e_0\).
Lemma~\ref{lem:coefficient} shows that its coefficient on \(K\) is
supported on \(K\cap\Sigma^{-1}J\Sigma\).
If \(h=\Sigma g\Sigma^{-1}\in J\) with \(g\in K\), then
\(h\bmod p^k\) is a polynomial \(\sum_{i=0}^{d-1}c_iB^i\).
The first rows of \(B,B^2,\ldots,B^{d-1}\) have successive leading
nonzero entries \(b_1\) in columns \(d,d-1,\ldots,2\).
All upper entries of \(h\) vanish modulo \(p^k\).
The resulting triangular system forces \(c_i\equiv0\pmod{p^k}\)
for \(i>0\), so \(h\) is scalar modulo \(p^k\).
Conversely, the conditions in \eqref{eq:C-character} give
\(\Sigma g\Sigma^{-1}\in\OO^\times K_k\subset J\). Hence
\[
 C=K\cap\Sigma^{-1}J\Sigma
  =K\cap\Sigma^{-1}(\OO^\times K_k)\Sigma.
\]

The central character is trivial. In \eqref{eq:theta}, the
superdiagonal terms contribute elements of \(\OO\), and the remaining
terms give the coefficient of \(e\) on \(C\) as
\[
 \lambda (h) =\psi \left (z_0^{-1}p^{-2k} \tr (B\cdot \Sigma g\Sigma ^{-1})\right )= \psi\left(z_0^{-1}\sum_{i=1}^{s}
                b_i p^{-2k(d-i+1)}g_{di}\right).
\]
Both \(\kappa\) and \(\Sigma\kappa\Sigma^{-1}\) belong to \(K\).
The first inclusion shows that \(\kappa\) normalizes \(K\).
Since \(\OO^\times K_k\) is normal in \(K\), the second shows
that \(\kappa\) also normalizes
\(\Sigma^{-1}(\OO^\times K_k)\Sigma\). It therefore normalizes
their intersection \(C\).
Conjugation by \(\kappa^{-1}\) on the left and \(\kappa\) on the
right replaces \(g_{d1}\) by
\[
 g_{d1}-\sum_{i=2}^{s}(b_i/b_1)p^{2k(i-1)}g_{di}
\]
and leaves the other last-row entries unchanged.
Substitution cancels the terms with \(i>1\), proving
\eqref{eq:C-character}.
Finally, \(g_{d1}\in p^{n-k}\OO\), so changing \(z_0\) within its
class modulo \(p^k\) does not change the character.
\end{proof}

\subsection{Projection to the newvector line}

Define
\[
 L=\{\diag(A,1):A\in\GL_s(\OO)\},\qquad
 C_n=C\cap H_n,\qquad C_L=C\cap L,
\]
and put \(v=v_{\new}\).

\begin{lemma}\label{lem:newvector-projection}
After multiplying \(e'\) by a scalar of absolute value one,
\begin{equation}
 P_Le'=a v,\qquad a>0.
 \label{eq:newvector-projection}
\end{equation}
\end{lemma}

\begin{proof}
Unitarity and \eqref{eq:sheared-coefficient} give
\(\pi(c)e'=\chi_C(c)e'\) for \(c\in C\).
The character \(\chi_C\) is trivial on \(C_n\) and \(C_L\).
We claim that \(H_n=LC_n\).
For \(h\in H_n\), write
\[
 h=\begin{pmatrix}A&y\\x&z\end{pmatrix}
  =\begin{pmatrix}z^{-1}A&0\\0&1\end{pmatrix}
   \begin{pmatrix}zI_s&zA^{-1}y\\x&z\end{pmatrix},
\]
where \(A\in\GL_s(\OO)\), \(z\in\OO^\times\), and
\(x\in p^n\OO^{1\times s}\).
The first factor lies in \(L\).
The second lies in \(C_n\), since
\(n=2dk\ge(2(d-i)+1)k\) for \(1\le i<d\).
The reverse inclusion is immediate.

The map \(L/C_L\to H_n/C_n\) is therefore a bijection of finite
coset spaces. Since \(e'\) is \(C_n\)-fixed, averaging over these
cosets gives \(P_Le'=P_{H_n}e'\).
Furthermore, \eqref{eq:sheared-coefficient} restricted to \(L\)
gives
\[
 \norm{P_Le'}^2=\pair{P_Le'}{e'}
 =\int_L\one_{C_L}(\ell)\dd\ell
 =\vol_L(C_L)>0.
\]
Newvector uniqueness, \(\pi^{H_n}=\C v\), proves
\eqref{eq:newvector-projection} after a phase adjustment.
\end{proof}

Define the lower-row subgroup and its character by
\begin{equation*}
 \begin{split}
 B_k&=\left\{h(x)=
       \begin{pmatrix}I_s&0\\x&1\end{pmatrix}:
                     x\in p^{n-k}\OO^{1\times s}\right\},\\
 \lambda_k(h(x))&=\psi(b_1p^{-n}x_1).
 \end{split}
\end{equation*}
For a compact group \(H\) and a unitary character \(\eta\), we use
\[
 P_H^\eta v=\int_H\overline{\eta(h)}\,\pi(h)v\dd h
\]
for the orthogonal projection onto the \((H,\eta)\)-isotypic
subspace. In particular, \(P_H^1=P_H\).

\begin{lemma}\label{lem:reverse-projection}
The vector \(P_{B_k}^{\lambda_k}v\) is nonzero. Its normalization
\begin{equation}
 w=\frac{P_{B_k}^{\lambda_k}v}{\norm{P_{B_k}^{\lambda_k}v}}
 \label{eq:auxiliary-vector}
\end{equation}
belongs to \(V_r\) for every \(1\le r\le n-k\).
\end{lemma}

\begin{proof}
Since \(n-k=(2d-1)k\ge(2(d-i)+1)k\) for \(i<d\), one has
\(B_k\subset C\) and \(\chi_C|_{B_k}=\lambda_k\).
Thus \(P_{B_k}^{\lambda_k}e'=e'\), and
\[
 \pair{P_{B_k}^{\lambda_k}v}{e'}
 =\pair{v}{e'}
 =\pair{v}{P_Le'}
 =a>0.
\]
For \(r\le n-k\), the inclusion \(B_k\subset H_r\) gives
\(P_{B_k}^{\lambda_k}v\in V_r\).
\end{proof}

To describe the symmetry of \(w\), let \(\mathbf e_i\) denote the
standard coordinate columns and set
\[
 L_k=\{\diag(A,1)\in L:
               A\mathbf e_1\equiv\mathbf e_1\pmod{p^k\OO^s}\}.
\]

For $\ell=\diag(A,1)\in L$, conjugation gives
$\ell^{-1}h(x)\ell=h(xA)$, and since $h(xA)\in B_k\subset C$ has
scalar class $z_0=1$, the character formula $\pi(c)e'=\chi_C(c)e'$
$(c\in C)$ yields
\begin{equation*}
 \pi(h(x))\pi(\ell)e'
 =\pi(\ell)\pi(h(xA))e'
 =\psi(b_1p^{-n}xA\mathbf e_1)\,\pi(\ell)e'
 \qquad (x\in p^{n-k}\OO^{1\times s}).
\end{equation*}
As $x$ ranges over $p^{n-k}\OO^{1\times s}$, the character
$x\mapsto\psi(b_1p^{-n}xA\mathbf e_1)$ coincides with
$\lambda_k(h(x))=\psi(b_1p^{-n}x_1)$ precisely when
$A\mathbf e_1\equiv\mathbf e_1\pmod{p^k\OO^s}$,
i.e.\ precisely when $\ell\in L_k$; indeed, since
$b_1\in\OO^\times$, the triviality condition is
$b_1p^{-n}x(A\mathbf e_1-\mathbf e_1)\in\OO$ for all
$x\in p^{n-k}\OO^{1\times s}$.

Applying $P_{B_k}^{\lambda_k}$ to \eqref{eq:newvector-projection} and
expanding the projection, character orthogonality on the compact
additive group $p^{n-k}\OO^{1\times s}$ gives
\begin{equation*}
\begin{aligned}
 aP_{B_k}^{\lambda_k}v
 =P_{B_k}^{\lambda_k}P_Le'
 &=\int_L\int_{B_k}\lambda_k(h(x))^{-1}
   \pi(h(x))\pi(\ell)e'\,dh(x)\,d\ell\\
 &=\int_L\Big(\int_{B_k}
   \psi\big(b_1p^{-n}(xA\mathbf e_1-x_1)\big)\,dh(x)\Big)
   \pi(\ell)e'\,d\ell\\
 &=\int_{L_k}\pi(\ell)e'\,d\ell
 =\vol_L(L_k)\,P_{L_k}e'.
\end{aligned}
\end{equation*}
In particular,
$P_{L_k}e'\ne0$, and $w$ is its normalization.

\subsection{The expanding root symmetry}

\begin{lemma}\label{lem:column}
For \(y=(y_1,\ldots,y_s)^T\in p^{-k}\OO^s\),
\begin{equation}
 \pi\left(1+\sum_{i=1}^s y_iE_{id}\right)e'
       =\psi(y_s)e'.
 \label{eq:column-character}
\end{equation}
\end{lemma}

\begin{proof}
Put \(u(y)=1+\sum_{i=1}^s y_iE_{id}\) and
\(\widehat y=(y_1,\ldots,y_s,0)^T\).
The definitions in \eqref{eq:translated-vector} give
\[
 t^{-1}u(y)t=1+Z_y,\qquad
 Z_y=(\Sigma\kappa^{-1}\widehat y)\mathbf e_d^T
       \in p^kM_d(\OO).
\]
For \(s=1\), one has \(\kappa=1\) and
\(p^{-2k}\tr(BZ_y)=y_1\).
For \(s\ge2\), the last row of \(B\) is \(\mathbf e_s^T\), and
\[
 p^{-2k}\tr(BZ_y)
  =y_s+(b_s/b_1)p^{2k(s-1)}y_1.
\]
The second summand lies in \(\OO\).
The \(K_k\)-character of \(e_0\) now gives
\eqref{eq:column-character} in both cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:invariant-vector}]
Take \(w\) from \eqref{eq:auxiliary-vector}.
Lemma~\ref{lem:reverse-projection} gives the asserted membership
in every \(V_r\) with \(r\le n-k\).
For \(u=1+xE_{1d}\in U_k\) and
\(\ell=\diag(A,1)\in L_k\),
\[
 \ell^{-1}u\ell
   =1+\sum_{i=1}^s x(A^{-1})_{i1}E_{id}.
\]
The relation
\(A^{-1}\mathbf e_1\equiv\mathbf e_1\pmod{p^k\OO^s}\)
shows that this column lies in \(p^{-k}\OO^s\).
If \(d\ge3\), its last coordinate belongs to \(\OO\), so
Lemma~\ref{lem:column} gives
\(
 \pi(u)\pi(\ell)e'=\pi(\ell)e'.
\)
Thus \(u\) fixes \(P_{L_k}e'\) and its normalization \(w\).

If \(d=2\), then \(A\in1+p^k\OO\) and
\(xA^{-1}-x\in\OO\). The same lemma gives
\(
 \pi(u)\pi(\ell)e'=\psi(x)\pi(\ell)e'.
\)
Consequently \(\pi(1+xE_{12})w=\psi(x)w\).
In either case \(U_k\) acts on \(w\) through a unitary character,
trivial when \(d\ge3\).
\end{proof}

\appendix
\section{Local families and automorphic occurrence}
\label{sec:families}

\subsection{Local families}

For a block of dimension \(a\), write
\(K_{a,r}=1+p^rM_a(\OO)\); thus \(K_{d,r}=K_r\).
The notation \(\theta_{B,k}\) extends to such blocks by the same
formula \eqref{eq:theta}.
We use additivity of conductor exponents under generic parabolic
induction \cite{JPSS} and the irreducibility of normalized induction
of unitary supercuspidal blocks \cite[Theorem 4.2 and Section 9]{Z}.
The odd-depth unramified minimax construction in dimension \(a\),
at depth \(2k-1\), has conductor \(2ak\) and the scalar type used
below; see \cite[Sections 6.3--6.4 and Theorem 6.5]{GK}.
Here \emph{unramified} refers to the parameter field.

\begin{lemma}\label{lem:parabolic}
Let \(d=\sum_{i=1}^m d_i\), and suppose that \(\pi_i\) contains
\(\theta_{B_i,k}\) on \(K_{d_i,k}\).
The normalized parabolic induction of \(\boxtimes_i\pi_i\)
contains \(\theta_{B,k}\), where \(B=\diag(B_1,\ldots,B_m)\).
\end{lemma}

\begin{proof}
Let \(\mathsf P\) be the corresponding standard parabolic, with
modulus character \(\delta_{\mathsf P}\), and choose a nonzero tensor
\(v\) of the given character vectors.
Inflate the Levi representation trivially over the unipotent radical.
Define a section supported on \(\mathsf P K_k\) by
\[
 f(qh)=\delta_{\mathsf P}(q)^{1/2}
       (\boxtimes_i\pi_i)(q)v\,\theta_{B,k}(h),
 \qquad q\in\mathsf P,\quad h\in K_k.
\]
On \(\mathsf P\cap K_k\), the modulus is one, the diagonal-block
characters agree, and the off-diagonal blocks have zero trace pairing
with \(B\). The section is therefore well defined and right
\(\theta_{B,k}\)-equivariant; compare \cite[Section 8]{HN}.
\end{proof}

Write \(\pi_1\boxplus\cdots\boxplus\pi_m\) for normalized parabolic
induction from the indicated blocks.

\begin{corollary}
\label{cor:principal}
Let \(d\ge3\), and let \(\chi_1,\ldots,\chi_d\) be unitary characters
of \(F^\times\) satisfying
\[
 \prod_i\chi_i=1,\qquad
 a(\chi_i)=2k,\qquad a(\chi_i\chi_j^{-1})=2k\quad(i\ne j).
\]
Then \(\chi_1\boxplus\cdots\boxplus\chi_d\in\mathscr R_d(k)\).
\end{corollary}

\begin{proof}
Write
\(\chi_i(1+p^kx)=\psi(p^{-k}\xi_i x)\), with
\(\xi_i\in\OO/p^k\OO\). Their residues are nonzero and pairwise
distinct. The product condition gives
\(\sum_i\xi_i=0\bmod p^k\).
Choose lifts with exact sum zero and put
\(B=\diag(\xi_1,\ldots,\xi_d)\).
Lemma~\ref{lem:parabolic} supplies the character.
The induction is irreducible and generic, has trivial central
character, and has conductor \(\sum_i a(\chi_i)=2dk\).
\end{proof}

At a fixed prime \(p\), this separated split family requires
\(d\le p-1\), together with the residual sum condition imposed by
the central character.

\begin{corollary}
\label{cor:minimax}
Suppose \(p\nmid d\).
Every unitary unramified minimax supercuspidal representation of
\(\GL_d(F)\) of depth \(2k-1\) and trivial central character belongs
to \(\mathscr R_d(k)\).
\end{corollary}

\begin{proof}
Its scalar type contains \(\theta_{B,k}\) with irreducible residual
characteristic polynomial of degree \(d\), and its conductor is
\(2dk\). In particular, \(B\) is invertible and regular semisimple
modulo \(p\).
The trivial central character implies \(\tr B\in p^k\OO\).
Replacing \(B\) by \(B-(\tr B/d)I_d\) preserves its character and
reduction and gives exact trace zero.
\end{proof}

\begin{corollary}\label{cor:mixed}
Suppose \(p\nmid d\) and \(d=\sum_{i=1}^m d_i\).
For each \(i\), let \(\pi_i\) be a unitary unramified minimax
supercuspidal representation of depth \(2k-1\) if \(d_i>1\), or
a unitary character of conductor \(2k\) if \(d_i=1\).
Assume that the block parameters \(B_i\) have pairwise coprime
residual characteristic polynomials and that
\(\prod_i\omega_{\pi_i}=1\), where \(\omega_{\pi_i}\) denotes the
central character. Then
\(
 \pi_1\boxplus\cdots\boxplus\pi_m\in\mathscr R_d(k).
\)
\end{corollary}

\begin{proof}
The induction is irreducible, unitary, and generic, and its conductor
is \(2dk\). The block parameter \(B=\diag(B_i)\) is invertible
with squarefree residual characteristic polynomial.
Its character occurs by Lemma~\ref{lem:parabolic}.
The central-character condition gives \(\tr B\in p^k\OO\);
subtracting \((\tr B/d)I_d\) gives exact trace zero without changing
the character or its reduction.
\end{proof}

The restriction \(p\nmid d\) in the last two corollaries is used
only to obtain an exact trace-zero lift. The local construction in
Theorem~\ref{thm:invariant-vector} assumes such a parameter directly.

\subsection{Automorphic occurrence}

Here we retain irreducible global automorphic representations in
order to record a stronger occurrence statement. Whenever the local
representation belongs to \(\mathscr R_d(k)\), this also supplies
\(\mathscr R_d(k)\)-automorphic newvectors in the sense of
Definition~\ref{def:RS-automorphic-vector}.

\begin{proposition}
\label{prop:occurrence}
Fix a compact open subgroup \(K^{(p)}\subset\bG(\A_f^{(p)})\).
Suppose \(\pi=\cInd_J^G\chi\) is irreducible and unitary, where
\(J\subset G\) is compact open and \(\chi\) is a smooth unitary
character. Then some irreducible automorphic representation
\(\Pi\subset L^2(X,\mu)\) satisfies
\[
 \Pi_p\simeq\pi,\qquad
 (\Pi_f^{(p)})^{K^{(p)}}\ne0.
\]
Here \(\Pi_f^{(p)}\) is the finite away-from-\(p\) component of \(\Pi\);
the archimedean component is not prescribed.
If \(\pi\in\mathscr R_d(k)\), one may in particular choose a unit
\(\mathscr R_d(k)\)-automorphic newvector \(\Phi\in\Pi\) fixed by
\(K^{(p)}\).
\end{proposition}

\begin{proof}
Choose a relatively compact identity neighborhood \(V_\infty\)
in \(\bG(\R)\). Discreteness of \(\bG(\Q)\) makes
\[
 \bG(\Q)\cap(\overline V_\infty\times J\times K^{(p)})
\]
finite. A nonidentity rational element has nonidentity real component,
so \(V_\infty\) can be shrunk until this intersection is the identity.
Choose \(b_\infty\in C_c^\infty(V_\infty)\) with \(b_\infty(1)=1\).
For a smooth vector \(f\) in the compact-induction model, define
\[
 (\mathcal P f)(g)=\sum_{\gamma\in\bG(\Q)}
 b_\infty(\gamma_\infty g_\infty)
 f(\gamma_p g_p)
 \one_{K^{(p)}}(\gamma_f^{(p)}g_f^{(p)}).
\]
The sum is locally finite and defines a smooth right
\(K^{(p)}\)-invariant function on compact \(X\).
For the inducing vector supported on \(J\) with value one at the
identity, \((\mathcal P f)(1)=1\).
Thus \(\mathcal P\) is a nonzero \(G\)-equivariant map, and
irreducibility makes it injective. The induced invariant positive
Hermitian form is a positive scalar multiple of the unitary form
on \(\pi\), so \(\mathcal P\) can be normalized to an isometric
embedding.

The discrete automorphic decomposition of \(L^2(X,\mu)\)
\cite{BJ} has an irreducible summand on which the projection of
this map is nonzero. Its \(p\)-component is \(\pi\), and the
projection preserves right \(K^{(p)}\)-invariance.
For the final assertion, write
\(\Pi\simeq\pi\widehat\otimes\Pi^{(p)}\) and choose a unit
\(K^{(p)}\)-fixed vector \(\xi\) in \(\Pi^{(p)}\).
Then \(\Phi=v_{\new}\otimes\xi\) has local cyclic representation
isomorphic to \(\pi\) and is fixed by \(H_{2dk}K^{(p)}\).
\end{proof}

\begin{proposition}
\label{prop:nonempty}
Let \(d\ge3\) be prime, suppose \(p\nmid d\), and let
\(\bG=\PGL_1(D)\) as in Theorem~\ref{thm:global}.
For every \(k\ge1\) and every fixed away-from-\(p\) finite level
\(K^{(p)}\), there is a unit \(\mathscr R_d(k)\)-automorphic
newvector on \(X\) fixed by \(K^{(p)}\).
It may be chosen in an irreducible global automorphic
representation whose \(p\)-component belongs to \(\mathscr R_d(k)\).
\end{proposition}

\begin{proof}
Let \(E/F\) be unramified of degree \(d\).
Choose a nonzero trace-zero element
\(\bar b\in\mathbb F_{p^d}\).
It does not lie in \(\mathbb F_p\), since the trace on that subfield
is multiplication by the nonzero scalar \(d\).
As \(d\) is prime, \(\bar b\) has degree \(d\).
Choose a lift \(\widetilde b\in\OO_E\), and put
\[
 b=\widetilde b-\frac{\operatorname{Tr}_{E/F}(\widetilde b)}{d}.
\]
Then \(b\in\OO_E^\times\) lifts \(\bar b\) and has exact trace zero.
Multiplication by \(b\) gives an invertible matrix \(B\) with
trace zero and irreducible reduction.

The character \(\theta_{B,k}\) extends to a unitary character
\(\lambda\) of \(E^\times K_k\) trivial on \(F^\times\).
Indeed, its restriction to \(1+p^k\OO_E\) is trivial on
\(1+p^k\OO\); extend the resulting character to the compact abelian
group \(E^\times/F^\times\).
This extension agrees with \(\theta_{B,k}\) on the intersection,
and \(E^\times\) normalizes \(\theta_{B,k}\).

The odd-depth unramified minimax construction gives
\[
 \pi_k=\cInd_{E^\times K_k}^{\GL_d(F)}\lambda,
\]
irreducible, unitary, and generic, of conductor \(2dk\) and trivial
central character. The inducing group is compact open modulo the
center. Proposition~\ref{prop:occurrence} applies to each \(\pi_k\).
\end{proof}

\section*{Acknowledgement of AI use}

The author used ChatGPT and DeepSeek as supplementary
tools for language editing, discussing mathematical
ideas, and exploring possible approaches to certain
arguments. The overall research strategy and the
development of the proofs were led by the author.
All mathematical arguments, computations, and
references were independently verified by the author,
who takes full responsibility for the contents of
the paper.

\end{document}